\documentclass[11pt]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,array,microtype}
\usepackage[dvipsnames]{xcolor}
\PassOptionsToPackage{hyphens}{url}
\usepackage{hyperref}
\definecolor{darkblue}{rgb}{0,0,0.7}
\hypersetup{colorlinks=true,citecolor=darkblue,linkcolor=darkblue,urlcolor=darkblue,
pdftitle={When do stretched Schubert coefficients become polynomial?},pdfauthor={Zachary Slonim}}
\newcommand{\defn}[1]{\emph{\textcolor{darkblue}{#1}}}
\makeatletter
\def\th@plain{\thm@notefont{}\itshape}
\def\th@definition{\thm@notefont{}\normalfont}
\makeatother
\newtheorem{thm}{Theorem}[section]
\newtheorem{prop}[thm]{Proposition}
\newtheorem{lemma}[thm]{Lemma}

\numberwithin{equation}{section}
\newcommand{\Sch}{\mathfrak S}
\newcommand{\code}{\mathsf{code}}
\DeclareMathOperator{\CT}{CT}

\title[Polynomiality thresholds for Schubert coefficients]{When do stretched Schubert coefficients become polynomial?}
\author[Zachary Slonim]{Zachary Slonim$^\star$}
\date{December 8, 2026}
\thanks{\thinspace $^\star$Department of Mathematics, UCLA, Los Angeles, CA 90095, USA. Email: \texttt{zachslonim@math.ucla.edu}}
\begin{document}
\begin{abstract}
Let $M(n)$ be the first stretch from which every stretched Schubert
coefficient indexed by three permutations in $S_n$ agrees with its
eventual polynomial. We show that $M(n)$ grows quadratically.
More precisely, the lower and upper limits of $M(n)/n^2$ lie between
$6/13$ and $5/9$. The lower bound comes from a family whose coefficient
is positive at one specified stretch and vanishes at every larger
stretch. For the upper bound, we estimate the same coefficient in two
ways, using ordinary Littlewood--Richardson coefficients and
localizations of double Schubert polynomials.
\end{abstract}
\maketitle

\section{Introduction}
\subsection{Historical background}
Fix three partitions $\lambda,\mu,\nu$. Their stretched
Littlewood--Richardson coefficient $c_{N\lambda,N\mu}^{N\nu}$ is
polynomial in $N$ for all positive integers $N$
\cite[Corollary~3]{DW}, \cite[Corollary~4.2]{Ras}.
In 2004 Kirillov conjectured the rationality of the generating
function for stretched Schubert structure constants
\cite[Conjecture~6.28]{Kir}.
Here stretching a permutation means multiplying each entry of its
Lehmer code by $N$. For Grassmannian permutations with a common
descent this recovers the stretching of partitions.

There can be exceptions at the first few stretches. Pak and
Robichaux constructed triples with coefficient one at $N=1$ and
zero for every $N\ge2$ \cite{PR}. Pak and Slonim used pipe dreams
to express the coefficients as signed sums of lattice-point counts.
They proved eventual quasipolynomiality with an exponential upper
bound on the starting point \cite[Theorems~1.1 and~5.5]{PS}.
Their examples include a coefficient
equal to one at $2n-6$ and zero from $2n-5$ onwards. Computations
through $S_7$ suggested that $2n-5$ might suffice in general
\cite[Theorem~1.3 and \S7.1]{PS}. Alexandersson proved eventual
polynomiality using divided differences and Watanabe's duality
\cite[Corollary~7.3]{Ale}. This leaves the question of how long
one has to wait for that polynomial.

\subsection{Main results}
Write $\Sch_u\Sch_v=\sum_w c_{u,v}^w\Sch_w$. For $w\in S_n$ put
\[
 \code(w)_i=\#\{j>i:w(j)<w(i)\},\qquad
 N*w=\code^{-1}(N\code(w)),
 \qquad f_{u,v,w}(N)=c_{N*u,N*v}^{N*w}.
\]
A code is padded with trailing zeroes when needed. Let $M(u,v,w)$
be the least positive integer $M$ such that $f_{u,v,w}(N)$ agrees
with its eventual polynomial at every integer $N\ge M$, and put
$M(n)=\max_{u,v,w\in S_n}M(u,v,w)$.

\begin{thm}\label{thm:main}
For $h=n-1$ and $n\ge2$,
\[
 M(n)\le\max\!\left\{3h,\ 1+\left\lfloor\frac{5h(h-1)}9\right\rfloor\right\}.
\]
For all sufficiently large $n$ there are triples in $S_n$ for which
the eventual polynomial is zero and the last positive stretch is
at least $(6/13)n^2-O(n^2/\log n)$. In particular,
\[
 \frac6{13}\le\liminf_{n\to\infty}\frac{M(n)}{n^2}
 \le\limsup_{n\to\infty}\frac{M(n)}{n^2}\le\frac59 .
\]
\end{thm}

The upper bound uses the pairs of positions in the two input codes.
When few pairs are strict inversions, an alternant expresses the
answer in ordinary Littlewood--Richardson coefficients with small
shifts. When many pairs are strict inversions, the two sorting
permutations are short. We bound how much of a localization term
can lie on one side of a cut in terms of those two lengths. Adding
the estimates leaves a quadratic in the size of the cut.

For the lower bound we arrange a Horn inequality whose two sides
differ by one before stretching. A block of equal entries in a
source code permits a bounded transfer of weight across this
inequality. The blocks in the two codes permit $T$ units in all.
At stretch $T$ the entire transfer is needed. We calculate the
coefficient there using the Cauchy identity and spectra of Hermitian
sums. Beyond $T$ the Horn inequality forces vanishing.

\section{Standard notation}
We use $h$ variables $x=(x_1,\ldots,x_h)$ and write
$x^d=\prod_i x_i^{d_i}$, $|d|=\sum_i d_i$ and
$d(I)=\sum_{i\in I}d_i$. The symbol $d^+$ denotes the decreasing
rearrangement. A permutation acts by $w(x_i)=x_{w(i)}$.
Write $s_i=(i,i+1)$, $w_0(i)=h+1-i$, $L=\binom h2$ and
$\rho=(h-1,\ldots,0)$. We index a Schubert polynomial by its
permutation or its code, as indicated by the subscript. In particular
$\Sch_{N\alpha}$ means the Schubert polynomial of code $N\alpha$.
The ordinary and isobaric divided differences are
\[
 \partial_i F=\frac{F-s_iF}{x_i-x_{i+1}},\qquad
 \pi_i F=\partial_i(x_iF).
\]
Products along a reduced word define $\partial_w$ and $\pi_w$.
The identity $\partial_{w_0}F=\operatorname{Alt}(F)/\Delta(x)$
uses $\Delta(x)=\prod_{i<j}(x_i-x_j)$. For dominant integral
$\lambda$, write $s_\lambda$ for its Schur character and
$\kappa_{w\lambda}=\pi_w x^\lambda$ for its \defn{key polynomial}.
Uniform shifts of $\lambda$ multiply these characters by determinant
powers. We use $W_+(x)=\prod_{i<j}(1-x_i/x_j)$ and write $\CT$ for
the constant term. Permutations are ordered by strong Bruhat order.
For a list $Na+b$, we call $a$ its list of slopes and $b$ its offset.
A position indexes a variable $x_i$. A rank is an index in a sorted list.

For dominant integral lists, $c_{\lambda,\mu}^{\nu}$ denotes the
coefficient of $s_\nu$ in $s_\lambda s_\mu$. It is positive exactly
when $\lambda,\mu,\nu$ occur as the decreasing eigenvalue lists of
Hermitian matrices $A,B,A+B$. We use the following form of the Horn
inequalities. To $I=\{i_1<\cdots<i_d\}\subseteq[h]$ attach the
partition $\eta(I)=(i_d-d,\ldots,i_1-1)$. Whenever
$c_{\eta(I),\eta(J)}^{\eta(K)}>0$, feasible spectra satisfy
$\nu(K)\le\lambda(I)+\mu(J)$. These inequalities and trace equality
characterize feasibility \cite{Fulton}. Thus a violation excludes
$(\lambda,\mu,-w_0\nu)$ from the tensor cone for the trivial
representation.

\section{The upper bound}\label{up-sec}

Set $h=n-1$ and write $\alpha,\gamma,\tau$ for the three codes in
$h$ positions. Let $G$ be the total number of strict inversions in
the two source codes.
We assume $|\alpha|+|\gamma|=|\tau|$, since otherwise the coefficient is zero.

\subsection{Sorting the codes}
Write $\Delta(x)=\prod_{i<j}(x_i-x_j)$, $\rho=(h-1,\ldots,0)$,
$\mathbf1=(1,\ldots,1)$, and $T=\max\tau_i$. Watanabe's pairing
\cite[Lemma~7.4]{Wat}, in the form of \cite[(3)]{Ale}, gives
\begin{equation}\label{up-ct}
 f_{u,v,w}(N)=\CT\,x^{-NT\mathbf1}\Delta(x^{-1})
       \Sch_{N\alpha}(x)\Sch_{N\gamma}(x)\Sch_{N(T\mathbf1-\tau)+\rho}(x).
\end{equation}
For each factor let $a$ be its weakly decreasing list of slopes and
let $\pi$ list the positions of the first $h$ permutation values from
largest to smallest. For $N\ge h$ this sorts by slope, breaking ties
by decreasing position for the sources and increasing position for the
third factor. Indeed, for positions $i<j$, a nonpositive code difference
implies increasing values, and a difference at least $j-i$ implies
decreasing values by Lehmer decoding. In particular the two source
sorters have total length $2L-G$. The sorting formula
\cite[Lemma~5.1]{Ale} gives $\partial_\pi x^{Na+\beta}$, with
\[
 \beta=\begin{cases}
 \code(\pi),&\text{for a source},\\
 (h-1)\mathbf1-d,&\text{for the third factor},
 \end{cases}
 \qquad d_i=\#\{j<i:\pi(j)<\pi(i)\}.
\]
Indeed sorting adds $\code(\pi)_i$ to the exponent at position
$\pi(i)$, and in the third factor that exponent already contains
$h-\pi(i)$.

\subsection{A bound from the source codes}\label{sec:degree}
For a code $\xi$, let $p$ list its positions in decreasing order of
their entries, breaking ties in decreasing order of position. Write
$a=\xi^+$, $d=\code(p)$, and $\delta=\rho-d$. Thus $|\delta|$ counts the strict
inversions $\xi_i>\xi_j$, $i<j$. We use subscripts $A,B,W$ for the
two sources and the target, respectively.

\begin{lemma}\label{lem:source-degree}
If $G=|\delta_A|+|\delta_B|$, then $M(u,v,w)\le\max\{3h,1+G\}$.
\end{lemma}
\begin{proof}
We first separate the symmetric part of a source. Introduce a second
alphabet $y$ and the polynomial
\[
 K(y,x)=\prod_{i<j}(y_i-x_j).
\]
For every polynomial $F$ we have
$[\partial^y_{w_0}(F(y)K(y,x))]_{y=x}=F(x)$.
Indeed, in the alternant only the identity survives, and its kernel
value is $\Delta(x)$. Also
$\partial_{w_0}((\partial_i f)g)=\partial_{w_0}(f\partial_i g)$,
since applying $\partial_i$ to either product gives
$(\partial_i f)(\partial_i g)$. Thus for $N\ge h$ the source sorting
formula of \cite[Lemma~5.1]{Ale} gives
\[
 \Sch_{N\xi}(x)=\partial_p x^{Na+d}
 =\left[\partial^y_{w_0}\!\left(y^{Na+d}
              \partial^y_{p^{-1}}K(y,x)\right)\right]_{y=x}.
\]
The differentiated kernel is homogeneous of degree $L-\ell(p)=|\delta|$.
Its exponents in each variable are at most $h-1$, since a divided
difference preserves this coordinate bound. Each monomial $y^m x^j$
therefore contributes zero or a signed $x^j s_\lambda(x)$, where
$\lambda=(Na+d+m)^+-\rho\ge Na-\delta$ coordinatewise.
Here $Na+d$ decreases within and between slope blocks, and sorting
preserves coordinatewise inequalities.

Set $W=N*w$. The permutation $r=p_Ww_0$ sorts its first $h$ values
in increasing order. The product $Wr$ is Grassmannian at $h$, with
shape $\Lambda=Na_W-\delta_W$. In fact, the $i$th largest prefix value
loses precisely $(\delta_W)_i$ smaller values on its right when the prefix
is sorted. By the divided-difference rule a term of the Schubert
basis maps to $\Sch_{Wr}$ under $\partial_{r^{-1}}$ precisely when
it is $\Sch_W$. The Grassmannian case of Watanabe's pairing
\cite[Lemma~7.4]{Wat} thus extracts the required coefficient as
\[
 \CT\, W_+(x)x^{-w_0\Lambda}
 \partial_{r^{-1}}(\Sch_{N\alpha}\Sch_{N\gamma}),
 \qquad W_+(x)=\prod_{i<j}(1-x_i/x_j).
\]
Symmetric factors pass through the operator. For two source terms
as above it remains to differentiate $x^{j_A+j_B}$. Each resulting
monomial $x^m$ has $0\le m_i\le2h-2$. In the constant term we can
Weyl-symmetrize $x^{-w_0\Lambda+m}$, since the other two factors
are Schur characters. Explicitly the symmetrizer is
$F\mapsto\partial_{w_0}(x^\rho F)$, which preserves $\CT\,W_+F$
by the alternant formula. Schur orthogonality now gives zero or a
signed Littlewood--Richardson coefficient $c_{\lambda,\mu}^{\nu}$ with
\[
 \nu=-w_0\big((-w_0\Lambda+\rho+m)^+-\rho\big)\le\Lambda .
\]
All three weights and alternant signs have fixed affine formulas for
$N\ge3h$. Indeed the source intercepts before sorting are in $[0,2h-2]$,
and the target intercepts are in $[0,3h-3]$, since
$(w_0\delta_W)_i\le i-1$. A repeated alternant entry gives zero throughout
this range.

We recall why only the signs of
$\lambda(I)+\mu(J)-\nu(K)$ matter for polynomiality, for subsets
of the same cardinality. In Steinberg's formula \cite[Theorem~1.3]{Ras}
dilate the three weights by an integer $t$. Each summand is a type $A$
Kostant partition function at $t(\sigma\lambda+\tau\mu-\nu)+b$
with fixed $b$. Its chamber walls are cut hyperplanes. A fixed generic
perturbation of $b$ by a point in the root zonotope resolves all
zero slopes, including when the weights are on a wall. By
\cite[Theorem~13]{BV}, for large $t$ the summand is a polynomial
in the dilated weights determined by the indicated signs. Summing and
using homogeneous stretching polynomiality \cite[Corollary~4.2]{Ras}
lets us evaluate this polynomial at $t=1$. A determinant twist
gives the same statement for integral dominant weights.

By homogeneity we need only terms with $|\lambda|+|\mu|=|\nu|$.
Put $s=a_A(I)+a_B(J)-a_W(K)$. For $s>0$ the cut sum is at least
$Ns-\delta_A(I)-\delta_B(J)+\delta_W(K)\ge N-G$. Complements handle $s<0$ by
degree equality, and cuts with $s=0$ are constant. Thus the signs
are fixed for $N>G$ and $N\ge3h$, as required.
\end{proof}

\subsection{Localization}
Expand $\partial_\pi=\sum_s c_{\pi,s}s$, and set
$t=w_0s^{-1}$ and $y=w_0\pi^{-1}$, with $w_0$ the longest permutation.
Up to sign,
\begin{equation}\label{up-restriction}
 \Delta(x)c_{\pi,s}(x)=
 \Sch_y(z_{t(1)},\ldots,z_{t(h)};z)\big|_{z_j=x_{t^{-1}(j)}} .
\end{equation}
To verify this, apply $\partial_\pi$ in $Y$ to the longest double
Schubert polynomial $\prod_{i<j}(Y_i-x_{s(j)})$ and specialize $Y=x$.
Only the $s$ term survives, since a surviving permutation must agree
with $s$ on each initial set of positions. Its value before multiplication
by $c_{\pi,s}$ is $\pm\Delta(x)$. The restriction in
\eqref{up-restriction} is homogeneous of degree $\ell(y)=L-\ell(\pi)$.

Since $\Delta(x^{-1})=(-1)^L x^{-(h-1)\mathbf1}\Delta(x)$,
each numerator monomial in \eqref{up-ct} now gives a term
$x^{Na'+P}/\Delta(x)^2$ with $\sum_i a'_i=0$. Write $P=P_1+P_2+P_3$.
For a monomial $x^\omega$ in \eqref{up-restriction}, its contribution
is $s\code(\pi)+\omega$ for a source and $\omega-sd$ for the third
factor. Their total degrees are $L,L,0$ respectively.

\subsection{Cuts and chambers}
For $S\subseteq[h]$, write $z(S)=\sum_{i\in S}z_i$ for a coordinate
sum, and $C_k=L-\binom{h-k}{2}$ for the number
of edges of $K_h$ meeting a $k$-set. Let $R$ be the maximum of
$P(S)-2C_{|S|}$ over all terms and subsets, including the empty set.
Then
\begin{equation}\label{up-r}
 M(u,v,w)\le\max(h,1+R).
\end{equation}
Indeed, the constant term above is the partition function of two copies
of the positive roots $e_i-e_j$, $i<j$, at $Na'+P-2\rho$. Allocate two
units from each edge to its endpoints, aiming to cover the positive
entries of $P$. By max-flow min-cut the least total unmet demand is
$\max_S(\sum_{i\in S}(P_i)_+-2C_{|S|})\le R$:
vertices with $P_i<0$ may be removed from $S$. Allocate any
surplus arbitrarily, and call the resulting vector $D$. Then $P-D$
has total sum zero and positive mass at most $R$.
The root zonotope $Z=\sum_{i<j}[0,2](e_i-e_j)$ contains $2\rho-D$,
since $2\rho$ assigns every edge to its smaller endpoint.

Perturb this point generically into the interior of $Z$, changing each
cut sum by less than one. After adding the perturbed point to the
argument of the partition function, every cut of nonzero integral
slope has the sign of its slope for $N>R$, and every proper nonempty
cut of zero slope has fixed nonzero sign. The chamber walls lie in these
cut hyperplanes, since deleting an edge from a spanning tree gives
a cut. Thus all the translated arguments lie in one chamber or
outside the root cone. In the latter case the original arguments
are outside as well. In the former, if the chamber is $\mathfrak c$,
the partition function agrees with one polynomial at every lattice
point of $\{q-z:q\in\mathfrak c,\ z\in Z\}$
\cite[Theorem~13]{BV}. This proves \eqref{up-r}.

\subsection{A two-color inequality}
In a permutation, an inversion of labels $a<b$ means that $b$ precedes
$a$. We use strong Bruhat order.
\begin{lemma}\label{up-color}
Color $c>0$ labels blue and the rest red. For $w\le u$ let $v$ be the
number of blue--blue inversions of $w$ and $d$ the number of inversions
of $u$ whose smaller label is blue. Then
\[
 2(v-d)\le\ell(u)-d+\lfloor(c-1)^2/4\rfloor,\qquad
 v-d\le\#\{(r,b):r\text{ red},\ b\text{ blue},\ r<b\}.
\]
\end{lemma}
\begin{proof}
Build a reduced word for $u$ by inserting $h,h-1,\dots,1$ in their
prescribed order. Each new label moves right from the start of the
active list by a left-to-right sweep of adjacent comparisons. Choose
a reduced subword for $w$, and track the labels in this subword.
A label moves left at most once per sweep. For each blue $b$ count its
left moves across blue in red insertion stages ($r_b$), and across
red in blue insertion stages ($e_b$). The blue stages contain $d$
comparisons. Hence $v-d\le\sum_b(r_b-e_b)$. Each stage counted in
$r_b$ inserts a smaller red, proving the second inequality. The blue
labels it crosses are distinct and smaller than $b$. With
$a=\max_b(r_b-e_b)_+$ this gives
\[
 v-d\le\sum_{j=0}^{c-1}\min(j,a)=ca-\binom{a+1}{2}.
\]

There are also at least $\binom{a+1}{2}$ comparisons that produce no
blue--blue inversion. To see this, fix a blue $b$ attaining $a>0$.
At the start of the $j$th sweep counted in $r_b$, including the new
red label, at least $j-e_b$ reds precede $b$ in the active list.
Each red stage inserts one there and can lose at most one, with no
loss in a stage counted by $r_b$. A blue stage loses one only when
counted by $e_b$. Before $b$ moves left across blue, each of these
preceding reds except the newly inserted one occurs as the untouched
right operand of a comparison. The first comparison with a blue right
operand also has a red left operand. These give at least $(j-e_b)_+$
comparisons in this sweep. Summing gives the claim, including the
trivial case $a=0$. Consequently
\[
 (v-d)-(\ell(u)-v)\le ca-2\binom{a+1}{2}
 =a(c-1-a)\le\lfloor(c-1)^2/4\rfloor .\qedhere
\]
\end{proof}

\subsection{Restriction to a cut}
Fix a term in \eqref{up-restriction} and a set $S$ of size $k$ with
$c=h-k>0$. Put $B=t(S^c)$, so that $j=\omega(S^c)$ is its degree
in the $B$ variables before specialization. There is a $t'\ge y$
agreeing with $t$ outside the slots occupied by $B$, for which
\begin{equation}\label{up-free}
 j\ge\operatorname{inv}_B(t'),
\end{equation}
where the right side counts inversions internal to $B$.
Indeed, permute the $B$ labels in their slots, in orders indexed by
$S_c$. The restriction values give a function on $S_c$ that vanishes
unless the resulting permutation is above $y$, by Billey's formula
\cite[Theorem~3]{Bil}. Expand this function in the restriction functions
for $S_c$ using the $B$ variables, subtracting in increasing order of
length. The coefficients are polynomials: after all shorter values
have been killed, the value at $v$ is divisible by the difference for
each inverted pair, since exchanging the two labels shortens $v$ and
preserves the value when their variables coincide. The product of these
distinct factors is the diagonal restriction at $v$, up to sign.
Triangularity preserves all earlier zeroes. Every basis term has
$B$-degree $\ell(v)$, and all coefficients below the minimum feasible
length vanish. This proves \eqref{up-free}.

For a source, put $w=w_0t'$, $u=w_0y=\pi^{-1}$, and color
$H=w_0B=s^{-1}(S^c)$ blue. Then $w\le u$,
$v=\binom c2-\operatorname{inv}_B(t')$, and $d=\code(\pi)(H)$.
Since the source exponent has degree $L$,
\[
 P_i(S)-C_k=\binom c2-j-d\le v-d\qquad(i=1,2).
\]
For the third factor take $w=t'w_0\le u=yw_0$ and color $B$ blue.
Again $v=\binom c2-\operatorname{inv}_B(t')$. Write
$J=\#\{(b,r):b\in B,\ r\notin B,\ b<r\}$. The sum over $H$ of
the vector $d_i=\#\{j<i:\pi(j)<\pi(i)\}$ from the sorting formula
counts noninversions of $u$ with smaller label blue, since
$\pi w_0=y^{-1}$. It is therefore $\binom c2+J-d$, where the final
$d$ is the inversion count in Lemma~\ref{up-color}. As $P_3$ has
degree zero, its cut sum is at most $J+v-d\le kc$.

\begin{proof}[Proof of the upper bound]
We may assume $R>0$ and take a proper maximizing cut. Apply the first
inequality of Lemma~\ref{up-color} to each source, drop $-d$, and add
the third-factor bound. Since the source lengths sum to $h(h-1)-G$,
\[
 2R+G\le h(h-1)+2c(h-c)+(c-1)^2/2
 \le \frac{5h(h-1)+2}{3}.
\]
The last inequality is the square $(3c-2h+1)^2\ge0$.
Together with \eqref{up-r} and Lemma~\ref{lem:source-degree}, this
gives $M(n)\le\max\{3h,1+\lfloor 5h(h-1)/9\rfloor\}$.
Indeed $9\min(R,G)\le5h(h-1)+2$, and $5h(h-1)$ has residue
$0,1,3$ or $6$ modulo $9$. The case $h=1$ follows directly.
\end{proof}

\section{An exceptional stretch}\label{sec:family}

We construct three codes whose eventual coefficient is zero. On a
set of rows $P$ the target has one box more than the two sources
together. After stretching, this costs $N$ boxes. Ties in the two
source codes allow boxes to move onto $P$. We compute how many
can move and show that all of them can be used at once.

\subsection{The codes}
Choose integers $a,b\ge2$ and $t=2^g$, $g\ge2$. The physical rows, in order, are
\[
 S,\ H_1,\ldots,H_a,\ L_1,\ldots,L_b,\ Q .
\]
Every displayed block before $Q$ has $t$ rows. The block $Q$ has
$(2a+b)t$ rows. Write $P=[h]\setminus Q$, where
$h=(3a+2b+1)t$. We call the $H_j,L_j$ the donor blocks and
$S$ the sink. We use two copies of the same list of
multiplicities
\[
 (m_1,\ldots,m_{g+1})=(t/2,t/4,\ldots,1,1).
\]
In particular $m_l=\sum_{i>l}m_i$ for every $l\le g$.

Here are all three codes. The numbers in the table are preliminary
and each entry in a row has the indicated multiplicity. On $S$
and on $Q$ sort each of the three columns separately into increasing
order. Thus a row of the table specifies a pairing of eigenvalues,
which need not put them at the same physical position in the two codes.
Put $d=b+g+1$, $U=100d$, and
\begin{align*}
 A_j&=(b+1-j)U, & B_j&=(b+1-j)U+b-j,\\
 p_j&=A_j+B_{b+1-j}=(b+1)U+j-1, & K_j&=10(b+2)U4^{a-j}.
\end{align*}
The index on $K_j$ ranges from $1$ to $a$, on $A_j,B_j,p_j$ from
$1$ to $b$, and on $m_l$ from $1$ to $g+1$.
\begin{center}
\begin{tabular}{@{}lclll@{}}
 & multiplicity & first source & second source & target\\ \hline
$S$ & $m_l$ & $A_1+4d+2l$ & $B_b-4d+b-l$ & $p_1+b+l$\\
$H_j$ & $t$ & $2K_j$ & $K_j$ & $3K_j$\\
$L_j$ & $t$ & $A_j$ & $B_{b+1-j}$ & $p_j$\\ \hline
$Q$ & $t$ & $2K_j$ & $0$ & $2K_j$\\
    & $t$ & $0$ & $K_j$ & $K_j$\\
    & $t$ & $A_j$ & $B_{b-j}$ & $p_j+U+1$ \quad($1\le j<b$)\\
    & $m_l$ & $A_b-2l$ & $B_1+U/2+l$ & $p_b+U/2-l$
\end{tabular}
\end{center}
The last row describes $t$ rows of $Q$, called the anchor.
Multiply all entries by $G=100$. Increase the largest entry of
the target on $S$ by one and decrease its smallest anchor entry
by one. Both changes take place in singletons. Denote the resulting
two source codes by $\alpha,\beta$ and the target by $\tau$.
Every prefix ending at $S$, an $H_j$, or an $L_j$ now has target
degree exceeding the source degrees by one.

In decreasing order each source starts with $a$ ties between
$H_j$ and a group of $Q$. In the first source these are followed
by $S$, the groups of slopes $A_1,\ldots,A_b$, the anchor and
the zeroes. In the second they are followed by the anchor, the
groups of slopes $B_1,\ldots,B_b$, then $S$ and the zeroes.
Each of $A_j,B_j$ for $j<b$ gives another tie between $t$
rows of $P$ and $t$ rows of $Q$. The target starts with successive
bands $3K_j,2K_j,K_j$. Below them come all the remaining $Q$
rows, followed by $S$ and the $L_j$.

\subsection{The Horn inequality}
In each of the three decreasing lists take the ranks of the rows
in $P$, breaking source ties in favor of $P$. These rank sets
give a Horn inequality with the target on the left. Indeed, the
codimension at a chosen rank is the number of unchosen ranks
before it. Divide these numbers by $t$ and suppress repetitions
within a group of $t$ entries. On the head the two source lists
are both $(0,1,\ldots,a-1)$. Their termwise sum is the target
list. Below the head subtract $a$ from both source lists. They
become
\[
 (0,0,1,\ldots,b-1),\qquad (1,2,\ldots,b,b).
\]
Their sum in opposite orders is the constant $b$, exactly the
target codimension after restoring the $2a$. For each rank set
its Grassmannian partition is the reverse of its codimensions.
The target partition is thus a dominant sum of the first
partition and a permutation of the second. The straight path to that extremal weight stays dominant
after translation by the first partition, so the path rule gives a
positive Littlewood--Richardson coefficient \cite[Prop.~12]{LLM}.
This is the Horn criterion \cite{Fulton}. The inequality on the three unshifted lists fails
by exactly one.

In a tied source block let $D$ be the difference of the Lehmer
code values of its $Q$ and $P$ halves in the sorting permutation
that is increasing within ties. This counts later labels smaller
than the $Q$ labels and larger than the $P$ labels. The
differences, in the decreasing rank order of the groups, are
\[
 D_H(j)=(3a+2b-2j)t,\qquad
 D_A(j)=(a+2b-2j)t,\qquad
 D_B(j)=(a+b-j-1)t .
\]
The first formula applies to both heads, and the other two to
$j<b$. In a head block one counts the later donor and $Q$ groups,
omitting $S$, whose labels precede both halves. In the first
tail one again counts the later donor and $Q$ groups. In the
second tail the later donors precede the current donor physically,
so one counts only the remaining $Q$ groups. Set
$D_A(b)=D_B(b)=0$ for the unpaired blocks. The total capacity is
\begin{align*}
 T&=t\left(2\sum_{j=1}^aD_H(j)+
                 \sum_{j=1}^b(D_A(j)+D_B(j))\right)\\
  &=t^2(4a^2+6ab+3b^2/2-4a-5b/2+1).
\end{align*}
The choice of proportions comes from
\[
 \frac6{13}(3a+2b)^2-(4a^2+6ab+3b^2/2)=(2a-3b)^2/26.
\]
Henceforth $a=3s$, $b=2s$, with $s\ge2$. In particular
\begin{equation}\label{eq:family-size}
 h=(13s+1)t,\qquad T=(78s^2-17s+1)t^2 .
\end{equation}
Different scaled levels in each list are separated by at least
$G-2$, and $(G-3)T>3h^2$.

\begin{lemma}\label{lem:lock}
Expand the source Schubert polynomials in keys. Write each index as
$N$ times its slope list plus an offset. For $N\ge T$ only indices
with the prescribed multiset of slopes on every block can contribute.
Their combined offset on the selected Horn ranks is at most $T$ and
must be at least $N$. At $N=T$ each contributing pair has the full
offset $D_H(j),D_A(j)$ or $D_B(j)$ on every row of the corresponding
mixed donor half, zero on every unpaired donor, and total offset zero
on $S$. Its constant term factors over $P$ and $Q$ with the local
normalized duals. In each source the key with these donor offsets,
their negatives on the paired $Q$ halves, and zero elsewhere occurs
with coefficient one. Its restrictions to $S$ and $Q$ are Schur
characters.
\end{lemma}

We prove the lemma in Section~\ref{sec:lock-proof}.

\subsection{The coefficient at the boundary}
\begin{prop}\label{prop:family}
The codes above have last nonzero stretch $T$ and polynomiality
threshold $T+1$.
\end{prop}
\begin{proof}
Write $W_E=\prod_{i<j\in E}(1-x_i/x_j)$ and
$W_{E,F}=\prod_{i\in E,j\in F}(1-x_i/x_j)$ for consecutive
alphabets $E$ before $F$. Take $N=T$.
We evaluate the surviving pairs of Lemma~\ref{lem:lock}.
Within $P$ we localize on $S,H_1,\ldots,H_a,L_1,\ldots,L_b$.
Only the prescribed assignments of slopes to these alphabets can
contribute. Indeed a different assignment increases a prefix
sum by at least $(G-2)N$ by the Bruhat rank criterion. Orient
each root denominator as $1-x_i/x_j$ for $i<j$. Its geometric series
has nonnegative degree on every prefix. The affine shifts and
localization numerators can lose at most $3h^2$ on a prefix,
whereas the prescribed deficit is $N$.

Here is the cancellation of the cross terms. For two alphabets
$E,F$ the diagonal shuffle contributes $W_{E,F}^{-1}$ whenever
the decreasing rank order places $F$ before $E$. This follows
from the transposition coefficient of $\pi_i$, which is
$1/(1-x_i/x_{i+1})$. Each pair under discussion has all of its
ranks on the same side of the other alphabet. In the normalized
dual the ranks are in increasing target order. Its diagonal shuffle
has the same denominator; its monomial charge removes the
cross inversions in the sorting intercept, leaving the local
normalized duals. Explicitly, if $y$ is the minimal shuffle,
conjugation of $\partial_y$ by the staircase subtracts
$\#\{j<i:y(j)>y(i)\}$ at rank $i$, relative to $\pi_y$.
For each pair there is also one factor $W_{E,F}$ in the Weyl
product. Between two head groups, or between a head and a low
group, only the dual reverses the pair. Between two low groups
only the second source reverses it. Hence all donor-to-donor
factors cancel. Between $S$ and a head group both sources
reverse the pair. Between $S$ and a low group the second source
and the dual reverse it. The cross kernel left on $P$ is therefore
\[
                 \prod_{D\in\{H_1,\ldots,H_a,L_1,\ldots,L_b\}}
                    W_{S,D}^{-1}.
\]

Let $d_D$ be the per-row surplus on a donor block $D$. It is
$2D_H(j)$ on $H_j$ and $D_A(j)+D_B(b+1-j)$ on $L_j$. Each
block has $t$ variables and its local target is constant, so
its entire contribution to the kernel is
\[
 \CT_D\frac{W_D(\prod_{i\in D}x_i)^{d_D}}{W_{S,D}}
       =s_{(d_D^t)}(x_S)=(\textstyle\prod_{i\in S}x_i)^{d_D}.
\]
This is the Cauchy identity followed by Schur orthogonality.
Thus the donors contribute a single determinant of exponent
$R=\sum_Dd_D=T/t$. With $K_{A,S},K_{B,S}$ denoting the two
remaining sink keys, the test on $S$ is
\[
 \CT_S W_S x_S^{R\mathbf1-N\tau_S}\,
                      K_{A,S}K_{B,S}.
\]
This and the test on $Q$ are nonnegative by
Lemma~\ref{lem:lower-key-tests}, since the two local targets are
increasing. For the distinguished pair the keys on $S$ and
on $Q$ are Schur functions. It remains to show that the two
ordinary Littlewood--Richardson coefficients are positive.

We use the same elementary observation twice. Pair two diagonal
matrices of prescribed spectra. If two positions have opposed input
gaps of magnitudes $u,v$, conjugating the second matrix on their
plane changes the gap in the sum from $|u-v|$ continuously to
$u+v$. Thus one may transfer up to $\min(u,v)$ from the smaller
output to the larger. Disjoint pairs permit simultaneous
transfers. All the gaps used below exceed $N$ after the affine
shifts, and distinct output levels differ by more than $2N$.
Transferring $N$ on each pair therefore preserves the order of
the output groups. The feasible decreasing spectra form a convex
polytope. Every integral point satisfying these spectral
conditions gives a positive Littlewood--Richardson coefficient
by the Horn and saturation theorems \cite{Fulton}.

On $S$ pair the inputs as in the table. For $l\le g$ match group
$l$ bijectively with its successors and transfer $N$ on each pair
toward the successor. The input levels vary in opposite orders
and the baseline output increases with $l$. Use weight
$2^{l-1}/t$ for this feasible spectrum and $1/t$ for the original
diagonal spectrum. Since
$\sum_{i<l}2^{i-1}-2^{l-1}=-1$, the average loses $R$ on each
row except the final singleton, which gains $(t-1)R$. This is
precisely $N\tau_S-R\mathbf1$.

On $Q$ the distinguished source weights have lost $D$ on the
$Q$ half of every mixed block. In the diagonal pairing in the
table each non-anchor group $J$ therefore has a per-row deficit
$e_J\ge0$ and $\sum_J e_J=R$. To repair $J$, match its $t$
rows with the $t$ anchor rows and transfer $N$ on each pair
toward $J$. For a head group one input is zero and the other
is larger than every anchor value in that input. For a low
group its first input exceeds every first anchor value and its
second is below every second anchor value. The anchor output
is the smaller in both cases. Give this spectrum weight $e_J/N$.
Also, for each $l\le g$, match anchor group $l$ with its successors,
now transferring $N$ toward group $l$ since the anchor outputs
decrease with $l$. Give this spectrum weight $2^{l-1}/t$.
The weights sum to $R/N+(t-1)/t=1$. The average restores every
non-anchor row. Each anchor row first loses $R$ in the repairs,
then gains $R$ from the other matchings except the final singleton,
which loses $(t-1)R$. This gives exactly $N\tau_Q$.
Both local coefficients of the distinguished pair are positive.
The distinguished keys occur with coefficient one, and
all other surviving tests are nonnegative. The endpoint calculation
gives $f(T)>0$, while Lemma~\ref{lem:lock} gives $f(N)=0$ for $N>T$.
\end{proof}

\begin{proof}[Proof of the lower bound]
Take $t$ to be the largest power of two at most
$n/\log_2 n$ and $s=\lfloor(n/t-2)/13\rfloor$. Then
$s\asymp\log n$ and $t\le n-h<14t$. The largest code entry is
$O((b+g+1)^2 4^{3s})$. Since $n/t<2\log_2 n$, we have
$4^{3s}\le n^{12/13}$, so the entry bound is $o(t)$.
All three codes consequently fit in $S_n$. Equation~\eqref{eq:family-size}
gives $(6/13)h^2-T=(29s-7/13)t^2$, whence
\[
             M(n)\ge (6/13)n^2-O(n^2/\log n). \qedhere
\]
\end{proof}

\section{Proof of Lemma~\ref{lem:lock}}\label{sec:lock-proof}
For a decreasing integral list $\lambda$ let
$K_{w,\lambda}=\pi_w x^\lambda$, where $\pi_i f=\partial_i(x_i f)$.
This is the key of index $w\lambda$. We use Laurent keys, which
differ from ordinary keys by a determinant twist. Write
$W_+=\prod_{i<j}(1-x_i/x_j)$ and $\Phi(f)=\CT(W_+f)$.
We shall use two facts about this functional.

\begin{lemma}\label{lem:lower-key-tests}
If the dominant weights of three keys lie outside the tensor cone for
the trivial representation, then $\Phi$ of their product is zero.
If $\gamma$ is dominant, $K_1,K_2$ are keys, and $s$ is a Schur
character, then $\Phi(x^\gamma K_1K_2s)\ge0$.
\end{lemma}
\begin{proof}
For the first assertion put $G=\mathrm{GL}_h$ and take the lower
triangular Borel $B$. On the product $X$ of the three partial flag
varieties take the external product $A$ of the ample bundles of the
three dominant weights. Borel--Weil and the tensor cone hypothesis give
$H^0(X,A^d)^G=0$ for all $d>0$, so its semistable locus is empty.
For the three words take their Bott--Samelson varieties $Z_i$.
The endpoint map $f:Y=G\times^B(Z_1\times Z_2\times Z_3)\to X$ is
projective, with $Y$ smooth and projective. The invariant Euler
characteristic of $f^*A$ equals the stated constant term. Indeed,
Euler induction along each simple flag step applies $\pi_i$, and
induction over $G/B$ applies $\pi_{w_0}$, whose trivial multiplicity
on any input $F$ is $\Phi(F)$ by Weyl's formula. Teleman's refinement
lemma gives a stratification on $Y$ for
$f^*A+\epsilon H$ with $H$ equivariant relatively ample and
$\epsilon>0$ small. In its proof the weights of $f^*A$ are strictly
positive over each unstable stratum of $X$. Here these are all the
strata, so the upstairs semistable locus is empty and $f^*A$ is
strictly adapted. Invariant cohomology therefore vanishes in every
degree \cite[(1.2), (2.11a), (2.12i)]{Tel}.

For the second assertion, Joseph's decomposition theorem makes a
dominant monomial times a key a positive sum of keys
\cite[Theorem~2.11]{Jos}. The symmetrization of two keys is
Schur-positive as well. In fact
$\pi_{w_0}((\pi_i f)g)=\pi_{w_0}(f\pi_i g)$, since applying $\pi_i$
first gives $(\pi_i f)(\pi_i g)$ on both sides. Move the first word
onto the second key, apply Joseph's theorem, and symmetrize each
resulting key to its Schur character. The symmetric factor $s$
passes through symmetrization, and taking the trivial multiplicity
gives the claim.
\end{proof}

\begin{proof}[Proof of Lemma~\ref{lem:lock}]
We give the operator calculation since an arbitrary key expansion of
the product need not retain the individual donor offsets. Write $a^+$
for the sorted slopes of a source, $J$ for the permutations of its
equal blocks, $w_J$ for their longest element, and $v$ for the shortest
permutation taking $a^+$ to physical order. Put $d=\code(v)$.
By dominant sorting \cite[Lemma~5.1]{Ale} and the block alternant formula,
the source polynomial is
\begin{equation}\label{eq:lower-block-input}
 \partial_v\!\left(x^{Na^+}\prod_{D}s_{(w_Jd)|_D}(x_D)\right).
\end{equation}
Indeed the full word is $vw_J$ and its code is $w_Jd+\rho_J$,
where $\rho_J$ is the concatenation of the block staircases.
The Schur factor on a mixed block has shape $(H^t,l^t)$, with
$d=(l^t,H^t)$ there. On an unpaired block it is a monomial.

In Watanabe's formula absorb the determinant twist into the dual
factor. With $w$ the shortest sorter from $(-\tau)^+$ to $-\tau$,
the normalized dual is
$\widehat\partial_w x^{N(-\tau)^++e(w)}$, where
$\widehat\partial_i=x^{-\rho}\partial_i x^\rho=x_i^{-1}\pi_i$ and
$e(w)_j=\#\{i<j:w(i)>w(j)\}$. This follows from the sorting
identity applied to $N(C\mathbf1-\tau)+\rho$, since equal dual
slopes sort in increasing physical order. The original coefficient
is $\Phi$ of the two sources times this normalized dual.

For either family $E$ of operators, move multipliers to the right,
writing $m(g)$ for multiplication by $g$. The two identities needed
are
\[
 m(g)\partial_i=\pi_i m(x_i^{-1}s_i g)+m(\partial_i g),\qquad
 m(g)\widehat\partial_i=\pi_i m(x_{i+1}^{-1}s_i g)
                 +m\bigl(x_i\partial_i(x_i^{-1}g)\bigr).
\]
Thus $E_u=\sum_{p\le u}\pi_p m(g_p)$ in Bruhat order. Every
$g_p$ is a polynomial in the inverse variables of degree $\ell(u)$
in those variables. The coefficient at $p=u$ comes from taking
every reflection. Its monomial is $x^{-\code(u)}$ in the ordinary
case and $x^{-e(u)}$ in the conjugated case. Each crossed inversion
charges its larger label in the ordinary case, its smaller label
in the conjugated case, counted in their final positions.

Multiply each $g_p$ into the finite input in
\eqref{eq:lower-block-input}, or into $x^{e(w)}$ for the dual,
and expand in keys separately on equal-slope blocks. The offsets
have sum zero and positive mass at most $D_h=\binom h2$.
Indeed they initially subtract a nonnegative list of degree at most
$D_h$ from another of the same degree. The monomial span with these
bounds equals the corresponding key span: the monomials of a key
lie in the convex hull of permutations of its index, and keys are
unitriangular. Since distinct levels are separated by at least
$(G-2)N>2D_h$, the within-block keys become global keys after
multiplication by the slope monomial and application of $\pi_p$.
Collected source coefficients are nonnegative by the key expansion
of Schubert polynomials \cite{RS}.

For any physical prefix the minimum degree of a key is attained by
its indexing monomial. Its vertices come from permutations below its
word in Bruhat order \cite{FG}, and decreasing the word increases
the decreasing list assigned to the prefix componentwise. This
applies to the slopes, since right multiplication within equal
blocks preserves them. On each prefix of complete physical blocks
strictly before $Q$ the original product has slope degree $-1$.
Changing its assigned multiset in any factor increases this by at
least $G-2$. The three offsets can cost at most $3D_h$ and $W_+$
has nonnegative prefix degrees. Since $(G-3)T>3D_h$, all such terms
drop out.

Let $W$ permute the individual physical blocks, and write a source
or dual word as $u=u_W z$, where $z$ puts the labels of each physical
block in increasing rank order. The shuffle $z$ is shortest in
$WzJ$: it is increasing on each tied rank block, including a donor
half preceding its $Q$ half. Only indices of $WzJ$ assign the
prescribed slope multisets. To obtain them, move multipliers through
$E_{u_W}$ first and append a reduced word for $z$. Every letter of
$z$ must be taken. Otherwise the resulting word has the form $r y$
with $r\in W$ and $y$ represented by a proper subword of $z$,
contrary to minimality in $WzJ$. If $\pi_r m(g_r)$ is a term of
$E_{u_W}$, this unique branch gives
\[
 \pi_{rz}m\bigl(z^{-1}(g_r)x^{-d(z)}\bigr),
 \qquad d(z)=\code(z)\ \hbox{or}\ e(z),
\]
respectively. The length is additive since $z$ is left-minimal.
Subsequent block operators on the right do not change the right
coset modulo $J$. Consequently the selected source coefficients
are genuine coefficients in its key expansion.

In the dual the total offset on the ranks of each physical block
is zero. Its starting $e(u)$ counts all inversions ending there,
$e(z)$ removes those across physical blocks, and the degree of the
corresponding $g_r$ removes the internal inversions. No dual slope
is shared across blocks, so this remains true after sorting.
In a source, $u_W$ has no donor letters. Hence the donor multiplier
subtracts exactly its shuffle code, equal to its full code value
$l$ there. On a mixed $Q$ half the shuffle code is at least $l$
because $z$ is increasing on the tied block. Each such rank incurs
at least one further unit from the $Q$ operator. Indeed take the
reduced word that successively inserts the desired label into slot
$i$ by a right-to-left sweep. Every one of the indicated $Q$ labels
has a later, smaller label of slope zero. Its sweep ends in slot $i$
and both terms in the ordinary normal-order identity leave a charge
of at least one there: a nonzero $\partial_i$ of an inverse monomial
is divisible by $x_i^{-1}$ in the inverse variables. Subsequent
sweeps leave this slot fixed.

All exponents of $s_{(H^t,l^t)}$ lie between $l$ and $H$.
Thus the upper bounds on offsets on the two halves are $H-l$ and
$H-l-1$. These decreasing bounds persist in the within-block key
expansion. Indeed a key of index $\eta$ has $x_i$-degree at most
$\max_{j\ge i}\eta_j$. Every larger entry of $\eta$ already belongs
to its first $i-1$ positions, and the Bruhat criterion keeps it there
at every vertex. Unitriangularity gives a basis of the bounded span.
The Horn set picks the first $t$ sorted offsets in this block. Their
sum is at most $t(H-l)$, and equality requires every one of these
maxima to occur on the donor half. An unpaired donor has zero offset,
and the sink offsets sum to zero by the same internal/cross inversion
count (here $\code$ counts inversions starting in the sink).
These bounds sum to $T$ by the code calculation in the construction.
If their sum is below $N$, the sorted weights violate its Horn
inequality, as the dual contributes zero offset on its selected ranks.
Lemma~\ref{lem:lower-key-tests} gives vanishing for each signed dual
summand. In particular the coefficient vanishes for $N>T$.

To see that the stated source key occurs, take the full branch $v$.
In each mixed block its finite factor after removing determinants is
$x^{-(0^t,(H-l)^t)}s_{((H-l)^t,0^t)}$. Its unique weight of maximal
dominant shape $((H-l)^t,(l-H)^t)$ is that list itself, with
coefficient one. All other weights are strictly majorized by it,
and their keys form a basis of their monomial span. Constant blocks
give $1$. The product of the maximal monomials followed by $\pi_v$
therefore gives the required key. No shorter word gives its index,
since $v$ is shortest in $vJ$. Its $S,Q$ indices are increasing,
giving the two Schur characters on restriction.

At equality the donor maxima are physically on the donor halves.
The within-block permutations can be chosen to preserve these halves,
and $rz$ assigns them to their donor blocks. Thus the indexing
degrees on $P$ of the two source keys and the normalized dual sum
to zero. Only minimum $P$-degree faces contribute, including the
constant term of every cross factor of $W_+$. On this face a key
factors into the keys of its two restricted indices. Indeed for the
minimal shuffle between the two alphabets the only minimum-degree
vertex is its indexing weight: the prefix criterion forces both
subsets of ranks to agree and they are already decreasing within
each alphabet. This extremal weight has multiplicity one. Applying
the within-alphabet Demazure operators proves the assertion.
For the normalized dual use the same shuffle with just the two
alphabets $P,Q$. No dual slope is shared between them. Hence a
nondiagonal assignment in the minimal shuffle raises the slope
degree by at least $(G-2)N$. In the rational expansion of the
conjugated operators a step costs at most one inverse variable:
after orienting its denominator as $1-x_i/x_j$, $i<j$, its other
numerator is $1$ or $x_i/x_j$ up to sign. Thus a nondiagonal
assignment misses the minimum even after all $\ell(w)$ steps.
The diagonal shuffle subtracts $z e(z)$ in physical coordinates
and supplies one $1/(1-x_i/x_j)$ per cross inversion, $i\in P$,
$j\in Q$. Only the constant term of each such series has minimum
prefix degree. The remaining intercept $z(e(w)-e(z))$ counts
precisely the inversions internal to each alphabet. The two Levi
operators preserve prefix degree and are the local conjugated
operators, since the restricted staircases differ by constants.
This leaves the normalized duals of the two subcodes, proving the
factorization.
\end{proof}
\section{Final remarks and open problems}
The two constants in Theorem~\ref{thm:main} have different origins.
The ratio $6/13$ is the optimum of the quadratic form in the two
numbers of donor groups in Section~\ref{sec:family}. On the upper
side the quadratic in the complementary cut size is largest at
$c=(2h-1)/3$. It would be interesting to determine whether
$M(n)/n^2$ has a limit, and in particular whether it tends to $1/2$.

\medskip
\subsection*{AI disclaimer}
Except for minor edits by the author, this paper is fully written by ChatGPT-6.2 Astra Ultra in response to a short series of prompts. The author made no mathematical contribution to this work and does not claim credit for any of its results.

\end{document}